\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The partition conjecture for domination in Cartesian products is false}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\bx}{\mathbin{\square}}
\newcommand{\Z}{\mathbb{Z}}

\tikzset{vtx/.style={circle, draw, inner sep=0pt, minimum size=5.4mm, font=\scriptsize}}

\title[The partition conjecture is false]{The partition conjecture for domination in Cartesian products is false}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{05C69, 05C76, 05C70}
\keywords{domination number, Cartesian product, Vizing's conjecture, partition, packing number, counterexample}

\begin{document}

\begin{abstract}
Vizing's conjecture says that $\gamma(G\square H)\ge\gamma(G)\gamma(H)$ for the domination number of the Cartesian
product of two graphs. The survey of Bre\v{s}ar et al.\ (2012) states the partition conjecture, which would imply it: for
every graph $G$ there is a partition of $V(G)$ into $\gamma(G)$ parts such that for every $H$ some minimum dominating set of
$G\square H$, cut down to any one of the parts, projects onto a dominating set of $H$. We show that the partition conjecture
is false. It fails for the $5$-cycle $G$, together with a graph $H$ on $15$ vertices. We also show that a connected graph $G$
has such a partition if and only if it has $\gamma(G)$ vertices with pairwise disjoint closed neighborhoods. For these graphs
Vizing's inequality has long been known. Vizing's conjecture itself is not affected. The proofs are short and do not need a
computer. The other two conjectures in the same section of the survey that would imply Vizing's conjecture were disproved by
Pilipczuk, Pilipczuk and \v{S}krekovski in 2012.
\end{abstract}

\maketitle

\section{Introduction}

All graphs in this paper are finite and simple. A set $D$ of vertices \emph{dominates} a graph $G$ if every vertex of
$G$ is in $D$ or has a neighbor in $D$. The \emph{domination number} $\gamma(G)$ is the smallest size of such a set. The
\emph{Cartesian product} $G\bx H$ has the vertex set $V(G)\times V(H)$, and two vertices $(x,h)$ and $(x',h')$ are
adjacent if $x=x'$ and $hh'$ is an edge of $H$, or $h=h'$ and $xx'$ is an edge of $G$. Vizing's conjecture, posed as a
problem in 1963 \cite{Vizing63} and as a conjecture in 1968 \cite{Vizing68}, says that
\begin{equation}\label{eq:vizing}
  \gamma(G\bx H)\ge\gamma(G)\gamma(H)\qquad\text{for all graphs $G$ and $H$.}
\end{equation}
It is still open. The survey \cite{survey} by Bre\v{s}ar, Dorbec, Goddard, Hartnell, Henning, Klav\v{z}ar and Rall describes the
main approaches, and its Section~9 lists statements that are stronger or weaker than \eqref{eq:vizing}. Three of them are
conjectures that would imply \eqref{eq:vizing}. Two of these three were disproved by Pilipczuk, Pilipczuk and
\v{S}krekovski \cite{PPS} in 2012: Conjecture~9.6 on the independent domination number and Conjecture~9.2 on the
Barcalkin-German number, which is defined with clique covers. (Conjecture~9.6 still appears as Conjecture~5.9 in the
survey \cite{GH} of 2013.) We show that the third one, the partition conjecture, is false as well. Vizing's conjecture itself
is not affected.

The partition conjecture is about projections. Let $p_H$ be the map $(x,h)\mapsto h$ from $V(G)\times V(H)$ to $V(H)$.

\begin{conjecture}[Partition conjecture {\cite[Conjecture 9.7]{survey}}]\label{conj:partition}
For every graph $G$ there is a partition of $V(G)$ into $\gamma(G)$ sets $A_1,\dots,A_{\gamma(G)}$ such that for every
graph $H$ there is a minimum dominating set $D$ of $G\bx H$ for which each of the sets $p_H(D\cap(A_j\times V(H)))$
dominates $H$.
\end{conjecture}

This would imply \eqref{eq:vizing}, because the $\gamma(G)$ sets $D\cap(A_j\times V(H))$ are disjoint and each of them would
have at least $\gamma(H)$ elements.

\subsection*{Results}
Conjecture~\ref{conj:partition} fails for the $5$-cycle: Theorem~\ref{thm:five} gives a graph $H$ with $15$ vertices for
which no partition works. Theorem~\ref{thm:connected} determines all connected graphs $G$ for which there is a partition
as in Conjecture~\ref{conj:partition}. They are the connected graphs that have $\gamma(G)$ vertices with pairwise disjoint
closed neighborhoods. For these graphs $G$ the inequality $\gamma(G\bx H)\ge\gamma(G)\gamma(H)$ has long been known for all
$H$ \cite{BG,JK}, with a proof of a few lines. So for connected graphs the partition conjecture is true only where it
does not give anything new. Vizing's conjecture is known if one factor is a cycle \cite[p.~51]{survey}, so
Theorem~\ref{thm:five} concerns the method and not the inequality.

\subsection*{Related work}
Wu and Peng \cite{WP} study a related question: given a dominating set of $G\bx H$, are there $\gamma(G)$ dominating sets of
$H$ that together use every vertex $h$ of $H$ at most as often as it occurs as a second coordinate in the given set? They do
not ask for a partition of $V(G)$. The vertices that we call tests in the proof of Theorem~\ref{thm:connected} also occur
there, in \cite[Lemma 2.1]{WP}.

One can also ask for the property in Conjecture~\ref{conj:partition} for every dominating set of $G\bx H$ and not only for
some minimum one. This is easy, and it follows from a result of Han \cite[Proposition 3.6]{Han}: a partition works in this
sense for all $H$ if and only if each part contains a closed neighborhood. Conjecture~\ref{conj:partition} asks only for one
minimum dominating set. So we need graphs $H$ for which we know all minimum dominating sets of $G\bx H$.

\section{Notation}
We write $N(v)$ for the set of neighbors of a vertex $v$, $N[v]$ for $N(v)\cup\{v\}$, and $N[S]$ for the union of the sets
$N[v]$ with $v\in S$. Let $D$ be a set of vertices of $G\bx H$. For $h\in V(H)$ we call
\[
  D_h=\{x\in V(G):(x,h)\in D\}
\]
the \emph{column} of $D$ at $h$. A vertex $(x,h)$ is in $D$ or has a neighbor in $D$ if and only if $x\in N[D_h]$ or
$x\in D_{h'}$ for some neighbor $h'$ of $h$. So $D$ dominates $G\bx H$ if and only if
\begin{equation}\label{eq:column}
  N[D_h]\cup\bigcup_{h'\in N(h)}D_{h'}=V(G)\qquad\text{for every $h\in V(H)$.}
\end{equation}

\section{The 5-cycle}
Let $C_5$ have the vertex set $\Z_5=\{0,1,2,3,4\}$, where $x$ is adjacent to $x-1$ and $x+1$. The indices in this section
are also elements of $\Z_5$. Let $H_{15}$ be the graph with the $15$ vertices $a_i$, $t_i$, $u_i$ for $i\in\Z_5$, in which
$t_i$ and $u_i$ are adjacent to $a_i$, $a_{i+1}$ and $a_{i+2}$, and there are no other edges (Figure~\ref{fig:five}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}
  \foreach \i/\w in {0/90,1/18,2/-54,3/-126,4/162}
    \node[vtx,fill=black!15] (a\i) at (\w:1.75) {$a_{\i}$};
  \foreach \i/\w in {0/18,1/-54,2/-126,3/162,4/90} {
    \node[vtx] (t\i) at (\w:2.75) {$t_{\i}$};
    \node[vtx] (u\i) at (\w:0.75) {$u_{\i}$};
  }
  \foreach \i/\j/\k in {0/1/2,1/2/3,2/3/4,3/4/0,4/0/1} {
    \draw (t\i)--(a\i) (t\i)--(a\j) (t\i)--(a\k);
    \draw (u\i)--(a\i) (u\i)--(a\j) (u\i)--(a\k);
  }
  \begin{scope}[xshift=5cm,yshift=1.3cm,scale=0.65]
    \foreach \x in {0,1,2,3,4} {
      \node at (-0.9,-\x) {$\x$};
      \node at (\x,0.9) {$a_{\x}$};
      \foreach \i in {0,1,2,3,4} \draw (\i,-\x) circle (0.2);
    }
    \foreach \i/\x in {0/4,0/2,1/0,1/3,2/1,2/4,3/2,3/0,4/3,4/1} \fill (\i,-\x) circle (0.2);
  \end{scope}
\end{tikzpicture}
\caption{Left: the graph $H_{15}$. Right: the minimum dominating set $D^*$ of $C_5\bx H_{15}$. The rows are the vertices of
$C_5$, and the columns at the $t_i$ and $u_i$ are empty.}
\label{fig:five}
\end{figure}

\begin{theorem}\label{thm:five}
Let $H=H_{15}$. Then $\gamma(C_5\bx H)=10$. For every dominating set $D$ of $C_5\bx H$ with $10$ vertices and every partition
of $V(C_5)$ into two sets $A_1$ and $A_2$, at least one of the sets $p_H(D\cap(A_1\times V(H)))$ and
$p_H(D\cap(A_2\times V(H)))$ does not dominate $H$. Since $\gamma(C_5)=2$, Conjecture~\ref{conj:partition} is false for $G=C_5$.
\end{theorem}

\begin{proof}
In $C_5$ every set $N[x]$ has three elements, and $N[x]\cup N[x+2]=\Z_5$. So $\gamma(C_5)=2$.

\emph{Ten vertices are enough.} Let $D^*$ consist of the vertices $(i-1,a_i)$ and $(i+2,a_i)$ with $i\in\Z_5$. The column at
$a_i$ is $\{i-1,i+2\}$. It dominates $C_5$, because $i-1=(i+2)+2$ in $\Z_5$. The columns at the neighbors $a_i$, $a_{i+1}$,
$a_{i+2}$ of $t_i$ and $u_i$ are $\{i+4,i+2\}$, $\{i,i+3\}$ and $\{i+1,i+4\}$, and their union is $\Z_5$. So
\eqref{eq:column} holds for all vertices of $H$, and $D^*$ dominates $C_5\bx H$.

\emph{Fewer are not enough.} Let $D$ be any dominating set of $C_5\bx H$. For $x\in\Z_5$ let
\[
  I_x=\{i\in\Z_5:(x,a_i)\in D\}\qquad\text{and}\qquad T_x=\{i\in\Z_5:i,\,i+1,\,i+2\notin I_x\},
\]
and for $i\in\Z_5$ let $M_i=\{x\in\Z_5:i\in T_x\}$. If $x\in M_i$, then $x$ is in none of the columns at $a_i$, $a_{i+1}$ and
$a_{i+2}$. By \eqref{eq:column} for $h=t_i$ and for $h=u_i$, it is in $N[D_{t_i}]$ and in $N[D_{u_i}]$. Hence
$|M_i|\le3|D_{t_i}|$ and $|M_i|\le3|D_{u_i}|$. We count the pairs $(x,i)$ with $i\in T_x$ in two ways and get
\begin{equation}\label{eq:count}
\begin{split}
  |D|&=\sum_x|I_x|+\sum_i\bigl(|D_{t_i}|+|D_{u_i}|\bigr)\\
     &\ge\sum_x|I_x|+\frac23\sum_i|M_i|=\sum_x\Bigl(|I_x|+\frac23|T_x|\Bigr).
\end{split}
\end{equation}
Call two elements of $\Z_5$ consecutive if they differ by $1$. The size of $T_x$, the number of sets $\{i,i+1,i+2\}$ that
do not meet $I_x$, is as follows.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
$I_x$ & $|T_x|$ & $|I_x|+\frac23|T_x|$\\
\midrule
empty & $5$ & $10/3$\\
one element & $2$ & $7/3$\\
two consecutive elements & $1$ & $8/3$\\
two elements, not consecutive & $0$ & $2$\\
three or more elements & $0$ & at least $3$\\
\bottomrule
\end{tabular}
\end{center}
So every term in the last sum of \eqref{eq:count} is at least $2$, and $|D|\ge10$.

\emph{The partition.} Now let $|D|=10$. Then every term in the last sum of \eqref{eq:count} is $2$, so $|I_x|=2$ for every
$x$. The sum of the $|I_x|$ is already $10$, so all vertices of $D$ are of the form $(x,a_i)$. By \eqref{eq:column} for
$h=a_i$, the column of $D$ at $a_i$ dominates $C_5$ and has at least two elements. The five columns at $a_0,\dots,a_4$ have
$10$ elements together. So each of them has exactly two.

Suppose that $\Z_5$ is the disjoint union of $A_1$ and $A_2$ and that both projections dominate $H$. The projections contain only
vertices $a_i$, and no two of these are adjacent. So each projection contains all five $a_i$. In other words, every column of
$D$ at an $a_i$ meets both $A_1$ and $A_2$, and so it has exactly one element in $A_1$. We count the pairs $(x,i)$ with
$x\in A_1$ and $i\in I_x$. There is one for every $i$, which makes $5$, and there are two for every $x\in A_1$, which makes
$2|A_1|$. But $5$ is odd.
\end{proof}

\section{Connected graphs}
The \emph{packing number} $\rho(G)$ is the largest number of vertices of $G$ whose closed neighborhoods $N[v]$ are pairwise
disjoint. A dominating set meets every closed neighborhood, so $\rho(G)\le\gamma(G)$. We say that $G$ has the
\emph{partition property} if there is a partition of $V(G)$ as in Conjecture~\ref{conj:partition}.

\begin{theorem}\label{thm:connected}
A connected graph $G$ has the partition property if and only if $\rho(G)=\gamma(G)$.
\end{theorem}

For example, the cycle with $n$ vertices has packing number $\lfloor n/3\rfloor$ and domination number $\lceil n/3\rceil$. So it
has the partition property if and only if $n$ is divisible by $3$.

The easy direction of Theorem~\ref{thm:connected} holds for all graphs, and its proof is the known argument for Vizing's
conjecture in this case \cite{BG,JK}.

\begin{proof}[Proof of the easy direction]
Let $\rho(G)=\gamma(G)=k$ and let $N[v_1],\dots,N[v_k]$ be pairwise disjoint. Take any partition of $V(G)$ into sets
$A_1,\dots,A_k$ with $N[v_j]\subseteq A_j$. Let $H$ be a graph and $D$ any dominating set of $G\bx H$. For $h\in V(H)$ the
vertex $(v_j,h)$ is in $D$ or has a neighbor in $D$. So $D$ contains $(x,h)$ for some $x\in N[v_j]$, or $(v_j,h')$ for some
neighbor $h'$ of $h$. Hence $p_H(D\cap(A_j\times V(H)))$ contains $h$ or a neighbor of $h$.
\end{proof}

For the other direction let $G$ be connected, $V=V(G)$ and $n=|V|$. If $n=1$, then $\rho(G)=\gamma(G)=1$. Let $n\ge2$. We
construct a graph $H$ such that we know all minimum dominating sets of $G\bx H$. A dominating set of $G$ is
called \emph{minimal} if no proper subset of it dominates $G$.

\emph{The graph $H$.} The first vertices of $H$ carry labels, which are subsets of $V$.
\begin{enumerate}
\item[(i)] For every minimal dominating set $S$ of $G$ there are two vertices $c_S$ and $c'_S$ with the labels $S$ and
$V\setminus S$.
\item[(ii)] For every ordered pair $(t,u)$ of adjacent vertices of $G$ there are two vertices $q_{tu}$ and $r_{tu}$ with the
labels $\{u\}$ and $V\setminus\{t\}$, and they are joined by an edge.
\end{enumerate}
Let $C$ be the set of these vertices, and let $\lambda(c)$ be the label of $c\in C$. There are no other edges inside $C$. The
labels of $c_S$ and $c'_S$ are complements of each other, and so are the labels of $q_{tu}$ and $r_{ut}$. So $C$ consists of
$m=|C|/2$ disjoint pairs of vertices with complementary labels. We write $c'$ for the partner of $c$ in its pair, so that
$\lambda(c')=V\setminus\lambda(c)$.
\begin{enumerate}
\item[(iii)] For every set $X\subseteq C$ whose labels cover $V$, that is, $\bigcup_{c\in X}\lambda(c)=V$, there are $nm+1$
further vertices. Each of them is joined to all elements of $X$ and to nothing else. We call them the \emph{tests} for $X$.
\end{enumerate}
For a map $y\colon V\to V$ let
\[
  D_y=\{(x,c)\in V\times C:y(x)\in\lambda(c)\}.
\]
For every $x$ exactly one vertex $c$ of each complementary pair has $y(x)\in\lambda(c)$. So $D_y$ has $nm$ elements.

\emph{Step 1. Every dominating set $D$ of $G\bx H$ with at most $nm$ elements is one of the sets $D_y$.} For $x\in V$ let
$L_x=\{c\in C:(x,c)\in D\}$. Let $X\subseteq C$ be a set whose labels cover $V$. Suppose that $L_x$ does not meet $X$. Then for
each test $w$ for $X$ the vertex $(x,w)$ has no neighbor $(x,c)$ in $D$. So the column of $D$ at $w$ is not empty. This gives
$nm+1$ elements of $D$, a contradiction. So $L_x$ meets every $X$ whose labels cover $V$. In particular it meets every
complementary pair, and $|L_x|\ge m$. Since $D$ has at most $nm$ elements, $L_x$ contains exactly one vertex of every
complementary pair, for every $x$, and $D\subseteq V\times C$. The set $C\setminus L_x$ does not meet $L_x$, so its labels do not
cover $V$. Choose $y(x)\in V$ outside all of them. If $c\notin L_x$, then $y(x)\notin\lambda(c)$. If $c\in L_x$, then
$c'\notin L_x$, so $y(x)\notin\lambda(c')$ and $y(x)\in\lambda(c)$. Hence $L_x=\{c\in C:y(x)\in\lambda(c)\}$ for every $x$, and
$D=D_y$.

\emph{Step 2. If $y$ is the identity, $D_y$ dominates $G\bx H$.} The column of this set at $c\in C$ is $\lambda(c)$, and
the columns at the tests are empty. We check \eqref{eq:column}. The labels of the neighbors of a test cover $V$. The label $S$ of
$c_S$ dominates $G$. So does the label $V\setminus S$ of $c'_S$, by a theorem of Ore \cite{Ore}: if a vertex $v\in S$ had no
neighbor outside $S$, it would have a neighbor in $S$, because $G$ is connected and $n\ge2$, and $S\setminus\{v\}$ would still
dominate $G$. The label $V\setminus\{t\}$ of $r_{tu}$ dominates $G$, because $t$ has a neighbor. The label of $q_{tu}$ is
$\{u\}$. Its neighbor $r_{tu}$ has the label $V\setminus\{t\}$, and $t\in N[u]$.

By the first two steps $\gamma(G\bx H)=nm$, and every minimum dominating set of $G\bx H$ is one of the sets $D_y$.

\emph{Step 3. If $D_y$ dominates $G\bx H$, then $y$ is a bijection.} Let $x\in V$, let $t=y(x)$, and let $u$ be a neighbor of
$t$. The neighbors of $q_{tu}$ are $r_{tu}$ and tests. The columns of $D_y$ at tests are empty, and $(x,r_{tu})$ is not
in $D_y$, because $t\notin V\setminus\{t\}$. Since $(x,q_{tu})$ is dominated, there is an $x'\in N[x]$ with $(x',q_{tu})\in D_y$,
that is, $y(x')=u$. So with every vertex $t$ the set $y(V)$ contains all neighbors of $t$. Since $G$ is connected, $y(V)=V$, and
$y$ is a bijection.

\begin{proof}[Proof of the other direction]
Let $k=\gamma(G)$, and let $A_1,\dots,A_k$ be a partition of $V$ as in Conjecture~\ref{conj:partition}. For the graph $H$ that we
have constructed there is a minimum dominating set $D$ of $G\bx H$ such that all the sets $P_j=p_H(D\cap(A_j\times V(H)))$ dominate
$H$. By Steps 1 and 2 we have $D=D_y$ for some $y$. Let $S$ be a minimal dominating set of $G$. All neighbors of $c_S$ are tests, and
$P_j$ contains no test. So $P_j$ contains $c_S$ itself, which means that $y(x)\in S$ for some $x\in A_j$. Hence the set $y(A_j)$
meets every minimal dominating set of $G$, and so it meets every dominating set of $G$. In particular, $V\setminus y(A_j)$ does not
dominate $G$. So there is a vertex $v_j$ with $N[v_j]\subseteq y(A_j)$. By Step 3 the sets $y(A_1),\dots,y(A_k)$ are pairwise
disjoint. Therefore $N[v_1],\dots,N[v_k]$ are pairwise disjoint, and $\rho(G)\ge k=\gamma(G)$.
\end{proof}

\begin{remark}\label{rem:four}
The $4$-cycle is the only connected graph with at most four vertices whose packing number is smaller than its domination
number. For $G=C_4$, with the vertices $0,1,2,3$ in this order, a much smaller graph $H$ is enough. It has $16$
vertices: a vertex $a_e$ for each of the six pairs $e\subseteq\{0,1,2,3\}$, for each $v\in\{0,1,2,3\}$ a vertex that is joined to the
three $a_e$ with $v\in e$, and for each of the three ways to split $\{0,1,2,3\}$ into two pairs $e$ and $f$ two vertices that are joined to
$a_e$ and $a_f$. By computer, $\gamma(C_4\bx H)=12$, and the minimum dominating sets are the $24$ sets
$\{(x,a_e):y(x)\in e\}$, where $y$ is a permutation of $\{0,1,2,3\}$. They do not work for any partition into two sets $A_1$ and
$A_2$. The projections contain only vertices $a_e$, and no two of these are adjacent, so each projection would have to contain all
six. Then both $y(A_1)$ and $y(A_2)$ would meet all six pairs, so each of them would have at least three elements, but together they
have only four.
\end{remark}

\begin{remark}\label{rem:disconnected}
For disconnected graphs Theorem~\ref{thm:connected} is false. Let $X$ be the graph with the vertices
$v_1,v_2,v_3,v_4,b_{13},b_{14},b_{23},b_{24}$ in which the $b$'s are pairwise adjacent, $v_1v_2$ and $v_3v_4$ are edges, and
$v_i$ is adjacent to the two $b$'s that have $i$ in their index. Any two closed neighborhoods in $X$ meet, no vertex dominates
$X$, and $\{b_{13},b_{24}\}$ does. So $\rho(X)=1$ and $\gamma(X)=2$, and $X$ does not have the partition property. But the disjoint
union of two copies of $X$ has it, although its packing number is $2$ and its domination number is $4$. To see this,
note that every vertex $z$ of $X$ is in exactly two of the sets $N[v_1],\dots,N[v_4]$. If these are $N[v_i]$ and $N[v_j]$ with $i<j$,
put the first copy of $z$ into $A_i$ and the second copy into $A_j$. Given $H$, take the same minimum dominating set $D$ of
$X\bx H$ in both copies. Then the two copies of $D$, restricted to $A_j\times V(H)$, project onto
$p_H(D\cap(N[v_j]\times V(H)))$, and this set dominates $H$, as we saw in the proof of the easy direction.
\end{remark}

\section{Computations}

The proofs of all theorems are given above and do not use a computer. The ancillary program \file{verify.py} checks the examples
again and uses only the definitions. It finds all minimum dominating sets of $C_5\bx H_{15}$ by an exhaustive search. There are
exactly ten, the images of $D^*$ under the symmetries of $C_5$, and none of them works for any of the $15$ partitions of $V(C_5)$ into
two sets. It does the same for the $4$-cycle in Remark~\ref{rem:four}, whose statement about $C_4$ rests on this computation, and it
checks the graph $X$ of Remark~\ref{rem:disconnected}. It checks Steps 2 and 3 and the conclusion of the proof of
Theorem~\ref{thm:connected} for all $30$ connected graphs with two to five vertices. The program \file{second\_check.py} finds the
minimum dominating sets of $C_5\bx H_{15}$ again in another way, column by column. Both programs need only Python~3 and run in less than
a minute. The graphs are also in the file \file{examples.json}.

\subsection*{Acknowledgments}
The examples, the proofs, the programs and the text were made with generative AI tools under the author's direction. The
author takes full responsibility for the contents.

\end{document}